%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\hypersetup{pdftitle={A quadratic symmetry-breaking gap for symmetric octagons},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\conv}{\operatorname{conv}}
\PaperTitle{A quadratic symmetry-breaking gap for symmetric octagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{1 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
The vertex index $V(K)$ minimizes the sum of vertex gauges over all finite
polygons enclosing an origin-symmetric planar convex body $K$. Let $W(K)$
be the same minimum restricted to origin-centered quadrilaterals.
For the octagons
\[
 K_\varepsilon=\conv\{\pm e_1,\pm e_2,
 \pm(1-9\varepsilon,1-20\varepsilon),
 \pm(-1+20\varepsilon,40\varepsilon)\},
\]
we determine the second-order expansions of both indices and obtain
\[
 W(K_\varepsilon)-V(K_\varepsilon)
 =\left(\frac{319\sqrt2}{8}-55\right)\varepsilon^2
    +O(\varepsilon^3)>0
\]
for every sufficiently small positive $\varepsilon$. Their constant and
first-order terms agree. A uniform reduction by four necessary containment
inequalities, a transverse gauge cusp and an endpoint clamp identifies the
two minima with analytic scalar problems. The unrestricted problem selects
noncentral endpoints of the hexagon's limiting family of minimum enclosures.
The result uses the previously obtained hexagon classification and
localization; no effective positive parameter cutoff is obtained.
\end{abstract}
\PaperAssuranceStatus{These results are provisional candidate theorems.
The written proof has received adversarial AI correctness review and a
fresh-visible-context AI exposition assessment, followed by checked
clarifications. Exact checks support its algebra and enclosure inequalities. It imports
earlier candidate results. The continuous arguments have not received the
independent human or mechanical verification needed to treat them as
established; no qualified human mathematical examination or formalized proof
is documented.}

\section{Introduction}
The vertex index measures the cost of enclosing a convex body by finitely
many points, with each point charged its gauge in the body. Bezdek and
Litvak introduced this affine invariant and established the planar bounds
$4\leq V(K)\leq6$ for origin-symmetric bodies
\cite[Theorem~4.1(ii)]{BezdekLitvak}. The centered-quadrilateral restriction
$W$ satisfies $V\leq W$, but symmetry of the body need not make this
restriction harmless.
An earlier rational octagon satisfies $V(K)<W(K)$
\cite{BarritzSymmetryBreaking}; the question here is the local selection
mechanism and the order of the gap in a family with matching first-order terms.

The affine-regular hexagon
$H=\conv\{\pm e_1,\pm e_2,\pm(1,1)\}$ has
$V(H)=W(H)=C=3+2\sqrt2$, and its minimum enclosing quadrilaterals include a
noncentral one-parameter family~\cite{BarritzHexagon}.
The octagons $K_\varepsilon$ in the abstract converge to $H$.
The preceding first-order analysis
\cite[Theorem~2.1]{BarritzFirstOrder} gives, separately,
\begin{gather*}
 V(K_\varepsilon)=C+\kappa\varepsilon+o(\varepsilon),\qquad
 W(K_\varepsilon)=C+\kappa\varepsilon+o(\varepsilon),\\
 \kappa=\frac{9\sqrt2-11}{2}>0.
\end{gather*}
Those expansions do not determine which index is smaller, or the first
nonzero term of their difference. Nor can that question be settled by
expanding one selected centered upper enclosure: its cost need not equal $W$.

Theorem~\ref{thm:gap} resolves this question for the stated family, giving a
positive quadratic gap. The mechanism is selection along the entire flat
family of hexagon minima, rather than a derivative at a chosen optimizer.
Unrestricted minimizing enclosures can be chosen approaching its noncentral endpoints; the centered
problem remains at its central member. Thus the limiting asymmetry can be
of order one while its cost advantage is only of order $\varepsilon^2$.

The main difficulty is uniform control of arbitrary minimizing quadrilaterals,
including approaches to independent endpoints and changes of side contacts.
We use four necessary containment inequalities as a linear relaxation with
positive dual multipliers. A transverse gauge cusp absorbs both deviations
from the tied gauge rays and the possible endpoint deficits. This yields an
exact two-variable lower reduction without requiring the relaxed polygon
to remain feasible. Matching endpoint and centered enclosures give equality.
A positive derivative in the product of the two radial parameters then
selects the endpoint; ordinary analytic minimization supplies the expansions.
Figure~\ref{fig:selection} displays the limiting configurations.

The intended reader is familiar with planar polarity, convex gauges,
elementary linear duality and the implicit-function theorem. The complete
new reduction and its endpoint arguments are given here. The imported
hexagon value, equality classification and localization retain the candidate
status recorded in Section~\ref{sec:assurance}.

\input{selection_figure.tex}
\input{math.tex}

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The theorem concerns the displayed family and every sufficiently small
positive parameter. It gives no numerical cutoff, certified value at
$\varepsilon=1/500$, or sharp maximum over all symmetric octagons or planar
bodies. The scalar critical branches are locally unique; no broader enclosure
uniqueness theorem is claimed. An effective cutoff and extensions to other
perturbation directions are separate questions. The quadratic splitting here
is stronger than an isolated strict-gap witness: it identifies the mechanism
and the leading cost of symmetry along this family.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version~2.6, editorial edition~2~\cite{AIMR}, together with its organization
and readability companion~\cite{Readability}. The new theorems and their
imported premises have candidate status. Their support is the written
analytic proof, adversarial AI component review and exact finite algebra and
sign checks. The compactness and uniform analytic arguments are not
machine-certified. The accompanying Public Research Assurance Record maps
claims to evidence and remaining assurance limits. The protocol is not an
external accreditation or certification scheme.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with proof development, programming and
exposition. ChatGPT (OpenAI) reviewed the research proof and supplied an independently
written exact checker; Claude (Anthropic) reviewed the complete preceding
manuscript revision and reconstructed its exposition. The report identifies
the examined editions, disclosed contexts and checked clarifications. Robert Barritz directed the work and commissioned checks and
review, retaining release and correction responsibility. No qualified human
mathematical examination is documented. The fresh-visible-context AI exposition assessment was informed by a review
brief; it is not evidence of human mathematical understanding.

\paragraph{Tool and Computational Resource Disclosure.}
The load-bearing algebra checks use exact rational expressions and
$\Q(\sqrt2)$ sign tests in Python with SymPy. Additional sampled numerical
diagnostics are not proof premises. Finite replay requires neither a numerical solver,
accelerator, network nor an external AI service. Exploratory scalar numerical
values in the review are not proof premises. The report separates finite
checks from the analytic minimization and records actual execution scope.

\paragraph{Reproducibility and supporting material.}
The accompanying archive and subordinate report are identified by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_OCTAGON_QUADRATIC_GAP_SUPPORT_V1_20261101.zip}\\
\nolinkurl{report/PLANAR_OCTAGON_QUADRATIC_GAP_VERIFICATION_REPORT_V1_20261101.pdf}.
\end{quote}
The archive's \texttt{README.txt} and \texttt{verify\_support.py} provide
separate integrity and exact finite-replay routes. It includes the proof
sources, exact input articles, actual review and assurance record. Hashes
establish identity, not mathematical correctness.

\paragraph{Reuse and declarations.}
Original text, code and data are offered under CC0~1.0 Universal. Cited
works and software retain their applicable rights.

\paragraph{Corrections.}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the
edition and affected statement. Robert Barritz retains correction
responsibility. Released editions will be preserved and substantive
corrections linked to the affected version under the response process
recorded in the support.

\end{document}

%% file: selection_figure.tex
\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=1.08,line join=round]
\pgfmathsetmacro{\kk}{1/sqrt(2)}
\pgfmathsetmacro{\BB}{(1+sqrt(2))/2}
\pgfmathsetmacro{\AA}{(1+1/sqrt(2))/2}
\pgfmathsetmacro{\RR}{sqrt(2)}
\foreach \xx in {0,4.5}{
 \begin{scope}[shift={(\xx,0)}]
 \fill[gray!15] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
 \draw[thick] (1,0)--(1,1)--(0,1)--(-1,0)--(-1,-1)--(0,-1)--cycle;
 \node[font=\small] at (.2,.35) {$H$};
 \end{scope}}
\draw[thick,dashed] (-\AA,\AA)--(-\BB,-\BB)--(\AA,-\AA)--(\BB,\BB)--cycle;
\foreach \x/\y in {-\AA/\AA,-\BB/-\BB,\AA/-\AA,\BB/\BB}
 \fill (\x,\y) circle (1.5pt);
\node[above left,font=\small] at (-\AA,\AA) {$p$};
\node[below left,font=\small] at (-\BB,-\BB) {$q$};
\node[right,font=\small] at (\AA,-\AA) {$r$};
\node[above left,font=\small] at (\BB,\BB) {$s$};
\node[font=\small,align=center] at (0,-1.85)
 {Centered limit\\$Q=S=(1+\sqrt2)/2$};
\begin{scope}[shift={(4.5,0)}]
 \draw[thick,dashed] (-1,\kk)--(-1,-1)--(\kk,-1)--({sqrt(2)},{sqrt(2)})--cycle;
 \foreach \x/\y in {-1/\kk,-1/-1,\kk/-1,\RR/\RR}
  \fill (\x,\y) circle (1.5pt);
 \node[left,font=\small] at (-1,\kk) {$p$};
 \node[below,font=\small] at (\kk,-1) {$r$};
 \node[below left,font=\small] at (-1,-1) {$q=-v_0$};
 \node[above right,font=\small] at ({sqrt(2)},{sqrt(2)}) {$s=\sqrt2\,v_0$};
 \node[font=\small,align=center] at (0,-1.85)
  {Unrestricted endpoint limit\\$Q=1,\ S=\sqrt2$};
\end{scope}
\end{tikzpicture}
\caption{Limiting enclosures in physical coordinates in orientation $j=2$
of the map $R$ in Section~\ref{sec:localization}, with
$v_0=(1,1)$. Solid boundaries show the hexagon; dashed boundaries show
enclosing quadrilaterals. Both costs equal $3+2\sqrt2$ at zero. The
perturbation selects the right-hand endpoint for the unrestricted minimum,
with a quadratic advantage over the centered minimum. These are limit
configurations, not assertions about a specified positive parameter.}
\label{fig:selection}
\end{figure}

%% file: math.tex
\section{The family and the quadratic gap}
\label{sec:statement}

For an origin-symmetric planar convex body $K$, let
\[
 N_K(x)=\inf\{t\geq0:x\in tK\}
\]
be its gauge. We consider the vertex index and its centered-quadrilateral
restriction
\begin{align}
 V(K)&=\inf\left\{\sum_{i=1}^mN_K(p_i):
       K\subseteq\operatorname{conv}\{p_1,\ldots,p_m\},\ m\geq3\right\},
       \label{eq:def-V}\\
 W(K)&=\inf\left\{2\bigl(N_K(u)+N_K(v)\bigr):
       K\subseteq\operatorname{conv}\{\pm u,\pm v\},\ \det(u,v)\ne0\right\}.
       \label{eq:def-W}
\end{align}
All enclosing points are arbitrary real points. In \eqref{eq:def-V},
discarding redundant nonzero points lowers the objective without changing
the convex hull, so we may count only the actual extreme vertices of the
enclosure. We call such a vertex list genuine. In particular, $V(K)\leq W(K)$.

Put
\begin{equation}\label{eq:constants}
 C=3+2\sqrt2,\qquad T=1+\sqrt2,\qquad
 B=T/2,\qquad \kappa=\frac{9\sqrt2-11}{2}.
\end{equation}
For $0<\varepsilon\leq1/500$, write
\begin{equation}\label{eq:family}
 \begin{aligned}
 a&=1-9\varepsilon,& b&=1-20\varepsilon,\\
 v_\varepsilon&=(a,b),&w_\varepsilon&=(-b,40\varepsilon),\\
 K_\varepsilon&=\operatorname{conv}
       \{\pm e_1,\pm e_2,\pm v_\varepsilon,\pm w_\varepsilon\}.
 \end{aligned}
\end{equation}
These are genuine octagons \cite[Lemma~2.2]{BarritzFirstOrder}. They converge to
$H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\}$.
We abbreviate $N_{K_\varepsilon}$ to $N_\varepsilon$.

\begin{theorem}\label{thm:gap}
For the family \eqref{eq:family}, as $\varepsilon\downarrow0$,
\begin{align}
 V(K_\varepsilon)
 &=C+\kappa\varepsilon-
       \left(\frac{583}{4}+\frac{2567\sqrt2}{16}\right)\varepsilon^2
       +O(\varepsilon^3),\label{eq:V-expansion}\\
 W(K_\varepsilon)
 &=C+\kappa\varepsilon-
       \left(\frac{803}{4}+\frac{1929\sqrt2}{16}\right)\varepsilon^2
       +O(\varepsilon^3).\label{eq:W-expansion}
\end{align}
Consequently,
\begin{equation}\label{eq:gap}
 W(K_\varepsilon)-V(K_\varepsilon)
 =\left(\frac{319\sqrt2}{8}-55\right)\varepsilon^2+O(\varepsilon^3),
\end{equation}
and $V(K_\varepsilon)<W(K_\varepsilon)$ for every sufficiently small
positive $\varepsilon$.
\end{theorem}

The coefficient in \eqref{eq:gap} is approximately $1.391765799627165$.
The theorem does not supply a numerical cutoff, and does not assert a value
at $\varepsilon=1/500$. The earlier first-order result gives the same
constant and linear coefficient for both indices
\cite[Theorem~2.1]{BarritzFirstOrder}. The issue here is to control the
minimum over the entire limiting family, rather than expand a selected
upper enclosure. We first localize those minima, then replace arbitrary
nearby quadrilaterals by a lower relaxation. A strict transverse gauge
penalty makes that relaxation useful even at its endpoints.

\section{Localization and the centered supporting condition}
\label{sec:localization}

We use the earlier value $V(H)=C$ and the lower bound $6$ for genuine
pentagon enclosures of $H$ \cite[Theorem~1.1 and Section~5]{BarritzHexagon}.
The complete equality classification and localization are supplied by
\cite[Lemmas~3.1 and~5.1]{BarritzFirstOrder}. We recall their precise role.
Let
\begin{equation}\label{eq:R}
 R=\begin{pmatrix}1&-1\\1&0\end{pmatrix}.
\end{equation}
In base coordinates define, for $z=Q+S$ near $T$,
\begin{equation}\label{eq:radial-family}
 \bar p=\left(\frac{z}{z-1},\frac{S}{z-1}\right),\quad
 \bar q=(0,Q),\quad
 \bar r=\left(-\frac{z}{z-1},-\frac{Q}{z-1}\right),\quad
 \bar s=(0,-S).
\end{equation}
Every minimum enclosure of $H$, after cyclic labeling, belongs to one of
the three orientation families $R^j(\bar p,\bar q,\bar r,\bar s)$,
$j=0,1,2$, with $z=T$ and $Q,S\geq1$. The limiting parameter set is compact:
\begin{equation}\label{eq:E}
 \mathcal E=\{(Q,S):Q,S\geq1,\ Q+S=T\}.
\end{equation}
For sufficiently small positive $\varepsilon$, the unrestricted minimum
is attained by a genuine supporting quadrilateral. Every sequence of these
minimizers has a subsequence converging to one of these three families.
No new contact-type classification is assumed in the argument below.

For the centered minimum, the supporting condition requires a separate
justification. A bounded cost bounds its two diagonal vectors, uniformly
for small $\varepsilon$, since the moving gauges are uniformly comparable
to $N_H$. Convex-hull containment is closed, and a limiting pair of
diagonal vectors cannot become dependent while containing the
two-dimensional body. Thus a centered minimum is attained. The scaled
$H$ enclosure gives $W(K_\varepsilon)\leq C+O(\varepsilon)$, and
$V\leq W$ and the first-order theorem give convergence to $C$.
Every centered limiting minimum therefore has $Q=S=B$.

\begin{lemma}[Tightening a centered minimum]\label{lem:tighten}
For each $\varepsilon$, a centered minimizing quadrilateral can be chosen
with all its sides supporting $K_\varepsilon$.
\end{lemma}

\begin{proof}
Fix independent strip normals $m_1,m_2$ and let $x,y$ be their dual basis.
The quadrilateral with halfwidths $h_1,h_2>0$ has vertices
$\pm(h_1x+h_2y)$ and $\pm(h_1x-h_2y)$. Its half-cost is
\[
 \Phi(h_1,h_2)=N_\varepsilon(h_1x+h_2y)
                 +N_\varepsilon(h_1x-h_2y).
\]
This function is convex in either argument with the other fixed. It is
also even separately: changing the sign of $h_2$ exchanges the summands,
and changing the sign of $h_1$ exchanges their negatives. A convex even
function is nondecreasing on the nonnegative half-line. Reducing each
halfwidth to the support value of $K_\varepsilon$ therefore preserves
containment and centeredness and cannot increase the total cost.
The support values are positive, and the two fixed normals remain
independent, so the tightened strip intersection is a genuine quadrilateral.
Starting from a centered minimum gives the asserted supporting minimum.
This argument concerns the sum of the gauges, not separate monotonicity
of each vertex gauge.
\end{proof}

We select such supporting centered minima before reusing the proof of
\cite[Lemma~5.2, p.~10]{BarritzFirstOrder}. Its opening sentence invokes
that paper's unrestricted localization lemma to obtain a limiting equality
quadrilateral; for centered minima, the convergence paragraph above
replaces precisely this step. The remaining proof needs supporting sides
(Lemma~\ref{lem:tighten}), convergence to the equality set, and an upper
cost bound $C+O(\varepsilon)$, supplied by the centered enclosure in
\cite[Proposition~7.1]{BarritzFirstOrder}. It also uses
\cite[Lemma~4.1]{BarritzFirstOrder}, which is a growth estimate for
$H$-costs in normal charts and has no minimizer hypothesis. These
ingredients give the same uniform same-$z$ displacement representation;
no other use of unrestricted global minimality occurs in this reuse.

For orientation $j=1$, the coefficient needed here occurs inside the
proof of \cite[Proposition~6.1, p.~12]{BarritzFirstOrder}, in the display
$20A+B(22-20T)=T$, where $A=1+1/\sqrt2$ and $B=T/2$.
Together with the defect bound $\eta=O(\varepsilon)$ and
$z-T=O(\sqrt\varepsilon)$ in
\cite[Lemma~5.2, equation~(24), p.~10]{BarritzFirstOrder}, that proof gives
\begin{equation}\label{eq:j1-separation}
 \operatorname{cost}\geq C+T\varepsilon-O(\varepsilon^{3/2}).
\end{equation}
The centered upper enclosure in \cite[Proposition~7.1]{BarritzFirstOrder}
has cost $C+\kappa\varepsilon+O(\varepsilon^2)$. Since $T>\kappa$,
\eqref{eq:j1-separation} excludes orientation~$1$ for both kinds of
minimizers. The remaining proof deals uniformly with orientations $0$
and $2$, including both endpoints of \eqref{eq:E}.

\section{A four-contact lower relaxation}
\label{sec:wedge}

The polar description from \cite[Lemma~2.2]{BarritzFirstOrder} is
\begin{equation}\label{eq:polar}
 \begin{aligned}
 n_0&=(1,9\varepsilon/b),&
 n_1&=(20\varepsilon/a,1),\\
 n_2&=(-h,1),&n_3&=(-1,1/2),
 \qquad h=\frac{1-40\varepsilon}{b},
 \end{aligned}
\end{equation}
Consequently $N_\varepsilon(x)=\max_{0\leq i\leq3}|n_i\cdot x|$.
Consider any genuine enclosing quadrilateral with counterclockwise
vertices $p,q,r,s$ sufficiently near one of the two remaining compact
families. We impose no assumption on its actual support contacts.
Choose four points of the body in the side order $p q,q r,r s,s p$:
\begin{equation}\label{eq:contacts}
 \begin{array}{c|cccc}
 j&h_A&h_B&h_C&h_D\\\hline
 0&v_\varepsilon&w_\varepsilon&-v_\varepsilon&-w_\varepsilon\\
 2&-e_1&-e_2&e_1&e_2.
 \end{array}
\end{equation}
Hold $q,s$ fixed and define $p^*$ as the intersection of the lines
$q h_A$ and $s h_D$, and $r^*$ as the intersection of $q h_B$ and $s h_C$.
These intersections are analytic functions nearby. The starred
quadrilateral need not enclose the body; it will be used only as a lower
relaxation.

Let $J(x,y)=(y,-x)$ and put
\[
 a_*=J(q-h_A),\quad b_*=J(h_B-q),\quad
 c_*=J(s-h_C),\quad d_*=J(h_D-s).
\]
The four necessary side-containment inequalities give
\begin{equation}\label{eq:wedge-inequalities}
 \begin{aligned}
 a_*\cdot(p-p^*)&\geq0,&d_*\cdot(p-p^*)&\geq0,\\
 b_*\cdot(r-r^*)&\geq0,&c_*\cdot(r-r^*)&\geq0.
 \end{aligned}
\end{equation}
For example, $\det(q-p,h_A-p)\geq0$. Its value at $p^*$ is zero;
subtracting gives $a_*\cdot(p-p^*)\geq0$. Expanding the other three
edge determinants gives the other three inequalities in
\eqref{eq:wedge-inequalities}.

At $\varepsilon=0$, pull back by $R^{-j}$ and use
\eqref{eq:radial-family}. The normals are
\begin{equation}\label{eq:wedge-base}
 a_*=(Q-1,1),\quad d_*=(S,-1),\quad
 b_*=(-Q,1),\quad c_*=(1-S,-1).
\end{equation}
The unique gauge covectors at the two starred corners are $(1,0)$ and
$(-1,0)$ in these base coordinates, and
\begin{equation}\label{eq:wedge-dual}
 (1,0)=\frac{a_*+d_*}{z-1},\qquad
 (-1,0)=\frac{b_*+c_*}{z-1}.
\end{equation}
Moreover, $\det(a_*,d_*)=-(z-1)$ and
$\det(b_*,c_*)=z-1$. Thus both dual multipliers equal
$1/(z-1)>0$, uniformly on \eqref{eq:E}. In particular, neither
multiplier nor determinant degenerates when $Q=1$ or $S=1$.

The relevant physical gauge covectors at positive parameters are
\begin{equation}\label{eq:gauge-pairs}
 \begin{array}{c|cccc}
 j&g_p&g_r&\ell_1&\ell_2\\\hline
 0&n_0&-n_0&n_1&n_2\\
 2&n_2&-n_2&-n_0&-n_1.
 \end{array}
\end{equation}
Here $\ell_1,\ell_2$ are the two possibly active forms at $q$; their
negatives are the corresponding forms at $s$. To compute the limiting
strict gaps at $\varepsilon=0$ on $\mathcal E$, substitute $S=T-Q$ in
\eqref{eq:radial-family}. Each difference between the selected form and
any other signed form in \eqref{eq:polar} is affine in $Q$. Evaluating
at $Q=1,\sqrt2$ gives a minimum gap $1/(2\sqrt2)>0$ over the two
orientations and both corners. This includes $n_3$. At the limiting unit
$q$ and $s$ rays, all forms outside the indicated pair have gap at least
$1/2$; multiplying by $Q,S\geq1$ retains a positive common gap.

The dual systems, their solutions, and these gauge differences vary
continuously. On one uniform
neighborhood of the compact equality family their multipliers remain
positive and the selected forms remain uniquely active at $p^*,r^*$.
Since each selected form is a valid gauge lower bound at every point,
\eqref{eq:wedge-inequalities} implies
\begin{equation}\label{eq:wedge-bound}
 N_\varepsilon(p)+N_\varepsilon(r)
 \geq N_\varepsilon(p^*)+N_\varepsilon(r^*).
\end{equation}
For instance,
$N_\varepsilon(p)\geq g_p\cdot p\geq g_p\cdot p^*
=N_\varepsilon(p^*)$.
The four selected body points remain strict interior points of their
limiting sides, with barycentric weights $(z-1)/z$ and $1/z$.
The argument consequently includes changes of active contact, endpoint
normal charts, and slack sides: only four necessary containment
inequalities were used.

\section{The transverse cusp and the endpoint clamp}
\label{sec:clamp}

Use the gauge pair in \eqref{eq:gauge-pairs} to define analytic coordinates
\begin{equation}\label{eq:coordinates}
 \begin{aligned}
 Q&=\tfrac12(\ell_1+\ell_2)\cdot q,&
 \xi&=(\ell_1-\ell_2)\cdot q,\\
 S&=-\tfrac12(\ell_1+\ell_2)\cdot s,&
 \eta&=(\ell_1-\ell_2)\cdot s.
 \end{aligned}
\end{equation}
The transformations are invertible at zero and remain analytically
invertible nearby. The strict gaps above show, on both sides of each tie,
that
\begin{equation}\label{eq:cusp-gauges}
 N_\varepsilon(q)=Q+|\xi|/2,\qquad
 N_\varepsilon(s)=S+|\eta|/2.
\end{equation}
At zero, in base coordinates, the average and difference forms are
$(-1/2,1)$ and $(1,0)$, respectively. Hence
\[
 q=(\xi,Q+\xi/2),\qquad s=(\eta,-S+\eta/2).
\]
Differentiate the four line equations defining the starred corners at
$\varepsilon=0$ and $\xi=\eta=0$, holding $Q,S$ fixed. With $z=Q+S$,
the two systems are
\[
 \begin{aligned}
 (Q-1)d p_x^*+d p_y^*&=-\frac{Q-1/2}{z-1}\,d\xi,&
 S d p_x^*-d p_y^*&=-\frac{S-1/2}{z-1}\,d\eta,\\
 -Q d r_x^*+d r_y^*&=\frac{Q-1/2}{z-1}\,d\xi,&
 (1-S)d r_x^*-d r_y^*&=\frac{S-1/2}{z-1}\,d\eta.
 \end{aligned}
\]
Adding the two equations for each corner gives
\begin{equation}\label{eq:transverse-cancellation}
 d p_x^*=d r_x^*
 =-\frac{(Q-1/2)d\xi+(S-1/2)d\eta}{(Q+S-1)^2}.
\end{equation}
Thus the smooth sum $N_0(p^*)+N_0(r^*)=p_x^*-r_x^*$ has zero
transverse gradient along the entire radial family, including its
independent endpoints. The absolute-value terms in
\eqref{eq:cusp-gauges} do not cancel.

Name the smooth selected-form cost and its zero-transverse reduction by
\[
 \begin{aligned}
 \Sigma_{j,\varepsilon}(Q,S,\xi,\eta)
   &=g_p\cdot p^*+g_r\cdot r^*,\\
 \mathcal F_{j,\varepsilon}(Q,S)
   &=Q+S+\Sigma_{j,\varepsilon}(Q,S,0,0).
 \end{aligned}
\]
In particular, $\mathcal F_{0,\varepsilon}$ is a relaxed value, not a
claimed enclosure cost. At zero,
\begin{equation}\label{eq:G}
 \mathcal F_{j,0}(Q,S)=G(Q+S),\qquad
 G(z)=z+\frac{2z}{z-1},\qquad G'(T)=0.
\end{equation}
Also, an actual extreme vertex of an enclosure cannot lie in the interior
of the body. Its gauge is therefore at least $1$, so
\eqref{eq:cusp-gauges} gives
\begin{equation}\label{eq:deficits}
 (1-Q)_+\leq|\xi|/2,\qquad (1-S)_+\leq|\eta|/2.
\end{equation}
We will clamp to $Q^+=\max(Q,1)$ and $S^+=\max(S,1)$.

We now fix the outer domain and all its bounds before choosing the inner
domain. Let $\operatorname{dist}_1$ denote distance in the sum norm.
For a sufficiently small $\delta>0$, take the compact product collar
\[
 \mathcal K=\{(Q,S,\xi,\eta):
       \operatorname{dist}_1((Q,S),\mathcal E)\leq\delta,
       \ |\xi|,|\eta|\leq\delta\}.
\]
Choose $\delta$ and then one $\varepsilon_0>0$ so that throughout
$\mathcal K\times[0,\varepsilon_0]$, for both orientations, the
intersection denominators are nonzero, the dual multipliers are positive,
and the designated gauge gaps are strict. Impose at the same time
\[
 |\partial_\xi\Sigma_{j,\varepsilon}|,
 |\partial_\eta\Sigma_{j,\varepsilon}|<\tfrac14,
 \qquad
 |\partial_Q\mathcal F_{j,\varepsilon}|,
 |\partial_S\mathcal F_{j,\varepsilon}|<\tfrac14.
\]
For the last two bounds, use the base projection of $\mathcal K$.
All these choices are possible by compactness and continuity:
\eqref{eq:transverse-cancellation} makes the two transverse derivatives
zero on $\mathcal E\times\{(0,0)\}$ at zero, and
\eqref{eq:G} does the same for the two radial derivatives.
The outer collar $\mathcal K$ is now fixed.

Only now restrict actual configurations to the inner collar obtained by
replacing $\delta$ by $\delta/8$. Resetting $\xi,\eta$ to zero stays in
$\mathcal K$. For an actual enclosure, \eqref{eq:deficits} bounds the
total radial clamp displacement by
$(|\xi|+|\eta|)/2\leq\delta/8$, so the clamping segments also stay in
$\mathcal K$. These segments need not be feasible enclosures: we integrate
analytic functions on their domain. Any later restriction of the inner
localization collar leaves this fixed outer collar and its bounds intact.

Integrating the transverse derivatives of $\Sigma$ and adding
\eqref{eq:cusp-gauges} to \eqref{eq:wedge-bound} gives
\begin{equation}\label{eq:cusp-bound}
 \operatorname{cost}(\mathcal P)
 \geq\mathcal F_{j,\varepsilon}(Q,S)
                  +\frac{|\xi|+|\eta|}{4}.
\end{equation}
The radial derivative bounds already imposed on $\mathcal K$, together
with \eqref{eq:deficits}, show that clamping changes this reduced value
by at most $(|\xi|+|\eta|)/8$. Combining the two estimates gives the key
uniform lower bound
\begin{equation}\label{eq:clamped-bound}
 \boxed{\operatorname{cost}(\mathcal P)
 \geq\mathcal F_{j,\varepsilon}(Q^+,S^+)
                  +\frac{|\xi|+|\eta|}{8}.}
\end{equation}
In particular, configurations with $Q<1$ or $S<1$ have not been discarded.
For a centered quadrilateral, label opposite corners so that $r=-p$,
$s=-q$. Opposite chosen body contacts give $r^*=-p^*$, and
\eqref{eq:coordinates} gives $S=Q$, $\eta=-\xi$. The clamp preserves
$Q^+=S^+$, so the same lower relaxation applies to the centered problem.

\section{Reduced costs and matching enclosures}
\label{sec:reduced}

In orientation~$2$, zero transverse coordinates mean
\begin{equation}\label{eq:orientation2-lines}
 \begin{aligned}
 q&=-Qv_\varepsilon,\qquad s=Sv_\varepsilon,\\
 p&=\ell(q,-e_1)\cap\ell(s,e_2),\qquad
 r=\ell(q,-e_2)\cap\ell(s,e_1),
 \end{aligned}
\end{equation}
where $\ell(x,y)$ is the entire line through the distinct points $x,y$. Put
$z=Q+S$ and $\pi=QS$. The intersections are
\begin{equation}\label{eq:intersections}
 \begin{aligned}
 p&=\frac{\bigl(\pi a(a-b)-Sa,\ \pi b(a-b)+Qb\bigr)}{Qa+Sb-1},\\
 r&=\frac{\bigl(-\pi a(a-b)+Qa,\ -\pi b(a-b)-Sb\bigr)}{Qb+Sa-1}.
 \end{aligned}
\end{equation}
Their selected cost $Q+S+(-h,1)\cdot(p-r)$ simplifies to
\begin{equation}\label{eq:F}
 F_\varepsilon(z,\pi)=\frac{z\mathcal N}{\mathcal D},
\end{equation}
where
\begin{equation}\label{eq:ND}
 \begin{aligned}
 \mathcal D&=abz^2+(a-b)^2\pi-(a+b)z+1,\\
 \mathcal N&=abz^2+\pi(a-b)\bigl[(a+b)(b-ah)+(a-b)\bigr]\\
 &\qquad+z(a^2h-a+b^2-b)+1-ah-b.
 \end{aligned}
\end{equation}
Thus $\mathcal F_{2,\varepsilon}(Q,S)=F_\varepsilon(Q+S,QS)$.
The denominator factors as
$\mathcal D=(Qa+Sb-1)(Qb+Sa-1)$, and tends to $(z-1)^2$.
All these expressions are analytic on one fixed collar of the limiting
family.

For comparison, in orientation~$0$ use $q=Qe_2$, $s=-Se_2$ and the
contacts in \eqref{eq:contacts}. If $c=40\varepsilon$ and
$d=a(S-c)+b(Q-b)$, its $p$ corner is
\[
 p_0(Q,S)=\left(\frac{abz}{d},\ Q+\frac{b(b-Q)z}{d}\right),
 \qquad r_0(Q,S)=-p_0(S,Q).
\]
Hence its relaxed cost is $Q+S+n_0\cdot[p_0(Q,S)+p_0(S,Q)]$.
These rational functions are analytic with denominators bounded away from
zero on the fixed compact collar. Their Taylor remainders are therefore
uniform there. Expanding gives
\begin{equation}\label{eq:orientation-comparison}
 \mathcal F_{0,\varepsilon}(Q,S)-F_\varepsilon(Q+S,QS)
 =\frac{40z(z+1)}{(z-1)^2}\varepsilon^2+O(\varepsilon^3)>0.
\end{equation}
For example, the difference of the second coefficients follows by
subtracting
\[
 \frac{z(198\pi z-440\pi-499z^2+1200z-220)}{(z-1)^3}
 \quad\hbox{from}\quad
 \frac{z(198\pi z-440\pi-459z^2+1200z-260)}{(z-1)^3}.
\]
The zeroth and first coefficients agree. The leading coefficient in
\eqref{eq:orientation-comparison} is uniformly positive, so orientation~$0$
is dominated, without any assertion
that its relaxed polygon is feasible.

Differentiating \eqref{eq:F} gives the exact identity
\begin{equation}\label{eq:product-derivative}
 \partial_\pi F_\varepsilon
 =\frac{11\varepsilon^2z(9\varepsilon-1)
       (29\varepsilon z-2z+2)(40\varepsilon z+9z-20)}{\mathcal D^2}>0
\end{equation}
for all sufficiently small positive $\varepsilon$, uniformly for $z$
near $T$. The last three numerator factors tend to $-1$,
$-2\sqrt2$, and $9T-20=9\sqrt2-11>0$. For $Q,S\geq1$ at fixed sum $z$,
\begin{equation}\label{eq:product-range}
 \pi-(z-1)=(Q-1)(S-1)\geq0,\qquad
 \frac{z^2}{4}-\pi=\frac{(Q-S)^2}{4}\geq0.
\end{equation}
Every product in this interval is attained. Thus the unrestricted reduced
minimum has $Q=1$ or $S=1$, while the centered restriction has $Q=S=z/2$.
We next verify that these lower minima are actually attainable by enclosures.

\begin{lemma}[Endpoint and centered feasibility]\label{lem:feasibility}
For $S$ in one fixed neighborhood of $\sqrt2$, the polygon
\eqref{eq:orientation2-lines} with $Q=1$ is a genuine enclosure of
$K_\varepsilon$ for every sufficiently small positive $\varepsilon$.
The same holds for $Q=S=t$ with $t$ in one fixed neighborhood of $B$.
Their gauges and costs are those used in \eqref{eq:F}.
\end{lemma}

\begin{proof}
At the endpoint, $q=-v_\varepsilon$, and its two incident side lines
are exactly the body-edge lines through $-e_1$ and $-e_2$.
At zero and $S=\sqrt2$, the other two corners are
$p=(-1,1/\sqrt2)$ and $r=(1/\sqrt2,-1)$.
Testing the eight generators against the four counterclockwise sides
gives the following exhaustive classification of the $32$ determinants:
\[
 \begin{array}{l|r}
 \text{identically zero contacts}&6\\
 \text{strictly positive at }(0,\sqrt2)&24\\
 \text{zero at }\varepsilon=0\text{ for every }S,
       \text{ with positive first derivative}&2.
 \end{array}
\]
The two exceptional predicates are for $w_\varepsilon$ on $p q$ and
$-w_\varepsilon$ on $r s$. Their first derivatives at zero, keeping
$S$ variable, are respectively
\begin{equation}\label{eq:endpoint-slacks}
 \frac{20(S+1)}{S},\qquad
 \frac{20(S+1)(2-S)}{S}.
\end{equation}
At $S=\sqrt2$ they equal $20+10\sqrt2$ and $20$.
Both remain positive on a fixed small closed $S$ interval. Since each
zeroth-order determinant vanishes identically in $S$, dividing by
$\varepsilon$ gives an analytic function positive on a common parameter
rectangle. The $24$ strict limiting inequalities and the six exact
contacts persist there as well. Strict limiting corner turns give
genuineness. The starred-corner gauge gaps from Section~\ref{sec:wedge}
give the asserted $n_2,-n_2$ branches, while $q,s$ have gauges $1,S$.
The other endpoint is obtained by negation and cyclic labeling.

For the centered case put $X=ta$, $Y=tb$. The two absolute strips with
forms
\begin{equation}\label{eq:centered-strips}
 \alpha=\left(\frac{1-Y}{X},1\right),\qquad
 \beta=\left(-1,\frac{X-1}{Y}\right)
\end{equation}
intersect in the quadrilateral with corners $\pm(X,Y)$ and
the other two intersections in \eqref{eq:orientation2-lines}.
They remain independent. The designated axis contacts are exact; all
other axis inequalities have strict limiting slack. On $v_\varepsilon$
the absolute strip values are $1/t<1$. At $w_\varepsilon$, the
$\alpha$ inequality is strict at zero, and the delicate $\beta$ slack is
\begin{equation}\label{eq:centered-slack}
 1-\beta\cdot w_\varepsilon
 =20\varepsilon\left(1-2\frac{X-1}{Y}\right)
 =\frac{20\varepsilon(2-t-2\varepsilon t)}{t(1-20\varepsilon)}.
\end{equation}
After division by $\varepsilon$, this tends to $20(2/t-1)>0$ near $B$.
The opposite inequalities follow by symmetry and continuity. Equivalently,
the $32$ centered side/generator determinants split as four exact
contacts, $26$ positive limiting values, and two zero-limit values with
positive first derivatives $40t(2-t)/(2t-1)$. All limiting corner turns
are strict. Finally, the tied corner gauges are $t,t$ and the other two
have the strict $n_2,-n_2$ branches already identified.
\end{proof}

\section{Exact scalar minima and their expansions}
\label{sec:expansion}

\begin{theorem}\label{thm:scalar}
There is a fixed closed interval $I$ about $T$, contained in $(2,\infty)$,
such that for every sufficiently small positive $\varepsilon$,
\begin{equation}\label{eq:scalar-minima}
 V(K_\varepsilon)=\min_{z\in I}F_\varepsilon(z,z-1),\qquad
 W(K_\varepsilon)=\min_{z\in I}F_\varepsilon(z,z^2/4).
\end{equation}
Each scalar minimum is attained at an interior critical point that depends
real analytically on $\varepsilon$ near zero.
\end{theorem}

The condition $I\subset(2,\infty)$ makes $Q,S\geq1$ feasible at each
sum $z\in I$, with nonempty product interval $[z-1,z^2/4]$.

\begin{proof}
Choose $I$ small enough that all reduced denominators and gauge branches
are valid, and Lemma~\ref{lem:feasibility} supplies both upper enclosures
throughout $I$. Take the inner localization collar small enough that
clamped sums lie in the interior of $I$, retaining the fixed outer
collar and all its bounds from Section~\ref{sec:clamp}.
The matching enclosures show that each actual index is no larger than its
corresponding scalar minimum.

If equality failed for arbitrarily small parameters, select a violating
sequence and actual minimizing enclosures. For $V$ use the imported
quadrilateral localization. For $W$ select supporting centered minima by
Lemma~\ref{lem:tighten}. A subsequence converges to one of the three
exhaustive limiting orientations. Orientation~$1$ contradicts
\eqref{eq:j1-separation} and the centered upper bound. In orientations
$0,2$, the uniform bound \eqref{eq:clamped-bound} applies.
Use \eqref{eq:orientation-comparison} if the orientation is $0$.
Then \eqref{eq:product-derivative}--\eqref{eq:product-range} give the
endpoint scalar lower bound for $V$. For $W$ the clamp preserves $Q=S$,
and gives the diagonal scalar lower bound. Either contradicts the chosen
value below the corresponding scalar minimum. This subsequence argument
gives one common sufficiently-small parameter range, without assuming a
differentiable path of minimizing polygons.

Both scalar functions in \eqref{eq:scalar-minima} are analytic near
$(\varepsilon,z)=(0,T)$ and equal $G(z)$ at zero. Since
$G'(T)=0$ and $G''(T)=\sqrt2>0$, shrink $I$ so both second derivatives
are positive there for all sufficiently small $\varepsilon$. Their first
derivatives at the two fixed endpoints retain the opposite signs of
$G'$. Thus the scalar minima are interior and the analytic implicit
function theorem gives their analytic critical branches. This scalar
critical-point statement makes no additional enclosure-uniqueness claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Expansion of the exact rational cost gives, uniformly on the chosen
compact parameter domain,
\begin{equation}\label{eq:F-expansion}
 F_\varepsilon(z,\pi)
 =G(z)+\varepsilon f_1(z)+\varepsilon^2f_2(z,\pi)
       +O(\varepsilon^3),
\end{equation}
where
\begin{equation}\label{eq:f1-f2}
 \begin{aligned}
 f_1(z)&=-\frac{z(20z-49)}{(z-1)^2},\\
 f_2(z,\pi)&=-\frac{z[-198\pi z+440\pi+499z^2-1200z+220]}{(z-1)^3}.
 \end{aligned}
\end{equation}
At $T$,
\[
 f_1(T)=\kappa,\qquad
 f_1'(T)=-\frac{9+29\sqrt2}{2},\qquad G''(T)=\sqrt2.
\]
In both scalar problems the first-order term is independent of the
product. Their minimizing sums therefore satisfy
\begin{equation}\label{eq:radial-drift}
 z_\varepsilon
 =T-\frac{f_1'(T)}{G''(T)}\varepsilon+O(\varepsilon^2)
 =T+\left(\frac{29}{2}+\frac{9\sqrt2}{4}\right)\varepsilon
       +O(\varepsilon^2).
\end{equation}
The two branches need not agree beyond this order.
For a limiting product $\pi_0$, substituting
\eqref{eq:radial-drift} in \eqref{eq:F-expansion} gives the optimized
second coefficient
\begin{align}
 f_2(T,\pi_0)-\frac{f_1'(T)^2}{2G''(T)}
 &=\left(-22+\frac{77\sqrt2}{2}\right)\pi_0
       -\frac{891}{4}-\frac{2215\sqrt2}{16}.
       \label{eq:optimized-coefficient}
\end{align}
For the endpoint problem, $\pi_0=T-1=\sqrt2$; for the centered problem,
$\pi_0=T^2/4$. These substitutions yield
\eqref{eq:V-expansion} and \eqref{eq:W-expansion}. Analyticity of the
minimized values just proved supplies their $O(\varepsilon^3)$ remainders.
The common radial optimization correction cancels on subtraction.
Writing $c_V,c_W$ for the two optimized quadratic coefficients, the
mechanism is the product derivative times the limiting product range:
\[
 \begin{aligned}
 c_W-c_V
 &=\partial_\pi f_2(T,\pi)
       \left(\frac{T^2}{4}-(T-1)\right)\\
 &=\left(\frac{77\sqrt2}{2}-22\right)
       \frac{3-2\sqrt2}{4}
 =\frac{319\sqrt2}{8}-55.
 \end{aligned}
\]
Here $\partial_\pi f_2(T,\pi)$ is independent of $\pi$; it is the
$\varepsilon^2$ coefficient of \eqref{eq:product-derivative} at $z=T$.
This gives \eqref{eq:gap}. Its leading coefficient is positive:
$319\sqrt2>440$, since $2\cdot319^2>440^2$. This proves strictness for
every sufficiently small positive parameter.
\end{proof}

The scalar endpoint minimum in \eqref{eq:scalar-minima} is attained by an
enclosure with one corner exactly $-v_\varepsilon$ and opposite corner
$S_\varepsilon v_\varepsilon$, where $S_\varepsilon\to\sqrt2$.
Thus an unrestricted minimizing enclosure can be chosen with limiting
opposite corner gauges $1$ and $\sqrt2$. The perturbation selects an
endpoint of the flat hexagon minimizing family, although the resulting
cost advantage first appears at quadratic order.

%% file: main.bbl
\begin{thebibliography}{9}
\bibitem{BezdekLitvak}
K. Bezdek and A.~E. Litvak, On the vertex index of convex bodies,
\emph{Adv. Math.} \textbf{215} (2007), no.~2, 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
Public text: \href{https://arxiv.org/abs/1110.4334v1}{arXiv:1110.4334v1}.

\bibitem{BarritzHexagon}
R. Barritz, \emph{The vertex index of the affine-regular hexagon},
preprint, Version~1, 28 October 2026.
\href{https://doi.org/10.5281/zenodo.23733326}{doi:10.5281/zenodo.23733326}.

\bibitem{BarritzFirstOrder}
R. Barritz, \emph{Symmetric octagons with vertex index above the hexagonal value},
preprint, Version~1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23847073}{doi:10.5281/zenodo.23847073}.

\bibitem{BarritzSymmetryBreaking}
R. Barritz, \emph{Symmetry breaking in the planar vertex index},
preprint, Version~1, 28 October 2026.
\href{https://doi.org/10.5281/zenodo.23743624}{doi:10.5281/zenodo.23743624}.

\bibitem{AIMR}
R. Barritz, \emph{AI Assisted Mathematical Research Public Release Standard},
version~2.6, editorial edition~2, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.

\bibitem{Readability}
R. Barritz, \emph{Organization and readability of mathematical papers
prepared with AI}, Version~1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\end{thebibliography}
